\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,url}
\usepackage{xcolor}
\definecolor{refs}{RGB}{10,66,107}
\newcommand{\source}[2]{\leavevmode\pdfstartlink attr{/Border [0 0 0]} user{/Subtype /Link /A << /S /URI /URI (#1) >>}{\color{refs}#2}\pdfendlink}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newenvironment{proof}{\par\noindent\textit{Proof.}\enspace}{\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill$\square$\par\smallskip}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathbb G_m}
\newcommand{\T}{\mathbb T}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\de}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\dlog}{\mathrm d\log}
\newcommand{\hyp}{\textup{(TV)}}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\sfk}{sf}
\numberwithin{equation}{section}
\makeatletter
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep{\bfseries #1\ #2.}]\itshape}
\def\@oddhead{\small\itshape Integer shifts taking five factorials to squares\hfil\upshape\thepage}
\def\@oddfoot{}
\makeatother
\title{Finiteness of integer shifts taking five factorials to squares}
\author{Qiyuan Ma}
\date{19 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
\thispagestyle{plain}
\begin{center}
\begin{minipage}{0.82\textwidth}\centering
{\LARGE\bfseries \@title\par}
\end{minipage}\par
\medskip
{\large\@author\par}
\vspace{3pt}
{\small Shanghai Jiao Tong University\par}
\vspace{2pt}
{\small \source{mailto:mqyqwerty@sjtu.edu.cn}{\texttt{mqyqwerty@sjtu.edu.cn}}%
\enspace\textperiodcentered\enspace
\source{https://orcid.org/0009-0000-9532-0821}{ORCID 0009-0000-9532-0821}\par}
\smallskip
{\small\@date\par}
\end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
For an integer $A$, let $N(A)$ count the positive integers $n$ for which $n!+A$ is a positive square. We prove that only finitely many integers $A$ satisfy $N(A)\geq 5$. We use the truncated Vojta inequality from Theorem A of the December 2026 preprint of OpenAI, only for rational points and in dimension at most five. For four comparable solution indices, we show that the logarithm of the ratio of the largest factorial to the smallest is sublinear in the largest index. Joint congruences for factorial valuations allow us to apply height inequalities outside their exceptional loci. A pair of logarithmic bicanonical sections on a family of double covers gives an upper bound for the height of a cross-ratio, while a blow-up bounds cancellation in its denominator. The final step compares five moving targets with the square factors forced by the equation. The proof gives no numerical cutoff and leaves open the existence of a shift with four solutions.
\end{abstract}
\smallskip
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 11D85. Secondary 11G50, 11L20.\par
\par}
\section{Introduction}\label{intro}
For $A\in\Z$ put
\[
 N(A)=\#\{n\ge1:n!+A=m^2\text{ for some integer }m\ge1\}.
\]
Each admissible index contributes exactly one positive root. Ulas
\cite[Theorem~2.3]{Ulas} constructed infinitely many shifts with at least
three solutions and asked whether even one shift has four
\cite[Question~2.6]{Ulas}. The additional coefficient allowed in the
equations of D\k{a}browski and Ulas \cite{DU} changes the latter question.
For results counting solutions of $n!=P(m)$ with $P$ fixed, see
Bui, Pratt and Zaharescu \cite{BPZ}. Here the constant term varies.

\begin{theorem}\label{main}
Only finitely many integers $A$ have $N(A)\ge5$.
\end{theorem}
\noindent
Combining this with Ulas's construction gives
\[
 3\le \limsup_{|A|\to\infty} N(A)\le4 .
\]
The upper bound allows both an infinite family with four solutions
and finitely many exceptions with more than four solutions.
The proof gives no effective bound on the exceptional shifts.

\subsection*{Structure of the proof}
Write $a<b<c<d<e$ for five indices. A one-variable consequence of
the truncated height inequality makes $b,c,d,e$ comparable in size. The central step is the
following four-index estimate. We will apply the estimate first to the
four indices starting at $b$ and later to four starting at $a$.

\begin{proposition}\label{cluster}
Fix $\rho>0$. For four solutions at indices
$n_1<n_2<n_3<n_4=x$ with $n_1\ge\rho x$, as $x\to\infty$ one has
\[
 \log(x!/n_1!)=o(x),\qquad h(A/n_1!)=O_\rho(x).
\]
Here $h$ is the absolute logarithmic height. The estimates hold along
every such sequence, with $A$ allowed to vary.
\end{proposition}
The cross-ratio of the four factorials measures their spread on the
logarithmic scale, provided its numerator and denominator do not
cancel too much. We bound the cancellation using the blow-up of a
two-dimensional torus at a point. For the opposite bound we use a
double cover with four branch points. Keeping both points at infinity
in the open variety removes the contribution of the denominator of
$A/n_1!$ at this step.

Both height arguments must avoid fixed exceptional subvarieties.
Sections~\ref{exp} and~\ref{val} supply the requisite genericity.
We use a triangular argument with lattice directions to cover indices
whose ratios need not tend to one. Section~\ref{end} uses the height
bound at $b$ to control the radical of $A$ and hence the height at $a$.
A second application of Proposition~\ref{cluster} then brings all five
indices into an interval of length $o(e/\log e)$.

\section{Height estimates}\label{heights}
We use natural logarithms. For coprime integers $u,v$ with $v>0$ put
$h(u/v)=\log\max(|u|,v)$. For a rational projective point take the
logarithm of the largest absolute value in a primitive integral
representative. For a nonzero integer $t$ set
$\rad(t)=\prod_{p\mid t}p$ and $\sfk(t)=\prod_{v_p(t)\ {\rm odd}}p$.
We write $\vartheta(x)=\sum_{p\le x}\log p$.

\medskip\noindent
\textbf{Truncated height inequality \hyp{} \cite[Theorem~A]{OAI}.}
Let $X$ be a smooth, geometrically integral projective variety over
$\Q$ of dimension at most five, let $\cB$ be a reduced simple normal
crossings divisor, and let $H$ be an ample line bundle.
For each rational $\eps>0$ there is a proper closed subset containing
$\cB$ outside which all $P\in X(\Q)$ satisfy
\begin{equation}\label{tv}
 h_{K_X+\cB}(P)\le N^{(1)}_{\cB}(P)+\eps h_H(P)+O_\eps(1).
\end{equation}
For a fixed proper model away from finitely many primes, the count is
the sum of $\log p$ over primes at which the section of $P$ meets the
closure of $\cB$, once per prime. Changes at finitely many primes
cost $O(1)$.

We use the rational-point case of OpenAI's Theorem~A \cite{OAI},
in the setting of Vojta's truncated conjecture \cite{Vojta}.
In that theorem take $K=F=\Q$ and $r=1$. The normalized logarithmic
discriminant is zero. Projectivity implies properness, simple normal
crossings suffice for geometric normal crossings here, and an ample
bundle is big. The normalized prime weight is $\log p$. For the
formal statement \texttt{truncated\_height\_inequality} and external
verification of its Lean proof, see Sutherland \cite{Suth}.
We use the mathematical statement of Theorem~A as a cited result.

\subsection{Height conventions and exceptional sets}
We use the Weil height machine \cite[Chapter~B]{HS}. A fixed rational
map of projective varieties increases an ample height by at most a
constant factor and an additive constant away from its indeterminacy
locus. If $s_0,\ldots,s_l$ are sections of a line bundle $\cL$, then
\begin{equation}\label{sections}
 h([s_0(P):\cdots:s_l(P)])\le h_{\cL}(P)+O(1)
\end{equation}
off their common zero set. Indeed, on the blow-up of the base ideal,
the moving bundle differs from the pullback of $\cL$ by subtraction of
an effective divisor, whose height is bounded below off its support.

Call a sequence \emph{generic} on an integral variety if every proper
closed subset contains only finitely many of its terms. We may always
pass to a subsequence with this property on its closure, by choosing a
minimal closed set containing infinitely many terms. For rational
points we may do this over $\overline{\Q}$. The closure is irreducible
by minimality and is defined over $\Q$ by Galois invariance. In
particular, a fixed proper closed exceptional set causes no loss.
For a generic sequence with $h_H=O(B)$, $B\to\infty$, we may use
\eqref{tv} with error $o(B)$ in the sense of an upper bound. First fix
$\eps$, divide by $B$ and take a limit superior, then let $\eps$ tend
to zero. All varieties, maps and line bundles used in each such
application are fixed after passage to the subsequence.

\subsection{One solution and the radical of the shift}
\begin{lemma}\label{single}
For any $n\ge1$ and $A\ne0$ with $n!+A=m^2$,
$m\ge1$, one has
\[
 h(A/n!)\ll 1+n+\log\rad(A).
\]
\end{lemma}
\begin{proof}
Write $A/n!=u/v$ in lowest terms. Apply \eqref{tv} to $\PP^1$
with boundary $0,-1,\infty$ and auxiliary bundle $\mathcal O(1)$.
The log canonical bundle has degree one. The excluded points off the
boundary form a finite set and can be handled by increasing the constant.
With $\eps=1/4$ this gives
\[
 \tfrac34 h(u/v)\le\log\rad\big(uv(u+v)\big)+O(1).
\]
Put $G=\gcd(A,n!)$. Then $v=n!/G$, $u+v=m^2/G>0$.
For $p>n$ every exponent of $p$ in $u+v$ is even. Counting all primes
up to $n$ once, and using $u\mid A$, gives
\[
 \log\rad\big(uv(u+v)\big)
 \le\vartheta(n)+\log\rad(A)+\tfrac12\log(u+v).
\]
Since $\log(u+v)\le h(u/v)+\log2$ and $\vartheta(n)\ll n$, the result
follows.
\end{proof}

\subsection{Rational targets of small height}
We give the moving-target consequence of \hyp{} needed below.
The total space in the proof is fixed, even though the marked points
vary with the sequence.

\begin{lemma}\label{moving}
Let $B\to\infty$ be a scale along a sequence. At each
term let $r_1,\ldots,r_s$ be distinct integers of height $o(B)$,
with $1\le s\le5$. Mark the points $-r_i$ and optionally $\infty$ on
$\PP^1$. Put $\delta=1$ if infinity is marked and $0$ otherwise, and
$q=s+\delta\ge3$. For $z=u/v$ in lowest terms, $v>0$, assume
$h(z)\asymp B$ and $\prod_i(u+vr_i)\ne0$. Then
\begin{equation}\label{movingest}
 (q-2)h(z)\le
 \log\rad\!\left(v^\delta\prod_{i=1}^s(u+vr_i)\right)+o(B).
\end{equation}
\end{lemma}
\begin{proof}
First replace $z$ by $z+r_1$ and $r_i$ by $r_i-r_1$. This changes
$h(z)$ by $o(B)$, preserves the reduced denominator and the integers
$u+vr_i$, and makes the first target constant.
If the assertion fails by a positive multiple of $B$, pass to a
subsequence on which the tuples of targets are generic on a fixed
closed subvariety $W\subset\mathbb A^s$. We use $r_i$ also for its
coordinate functions. The pairs $(r,z)$ are generic on
$W\times\PP^1$. Indeed, otherwise a nonzero polynomial in $z$ over
$\Q[W]$ vanishes infinitely often. Some coefficient is nonzero at all
sufficiently late terms. The specialized coefficients have height
$o(B)$, so any rational root has height $o(B)$ by clearing
denominators and using the rational root test, a contradiction.

Choose a nonzero polynomial on $W$ whose principal open set $W^0$
is smooth and has all $r_i$ distinct. This is possible since the
generic point has these properties. On $W^0\times\PP^1$ remove the
marked sections. Take a smooth projective compactification $X$ of this
open set with reduced simple normal crossings boundary $\cB$, using
resolution in characteristic zero \cite{Hir}. As the first coordinate is constant,
$\dim X=\dim W+1\le s\le5$.
 
All fixed ample heights of the lifted points are $O(B)$ by the
rational map height bound. Away from a fixed finite set of primes,
the points reduce into the open set whenever the defining polynomial
of $W^0$ is a unit and no marked section is met. The logarithm of the
absolute value of this polynomial after clearing fixed denominators
is $o(B)$. The section $[u:v]$ meets a finite target precisely when
$p\mid u+vr_i$, and meets infinity precisely when $p\mid v$.
Consequently the right side of \eqref{movingest} bounds
$N^{(1)}_{\cB}$ up to $o(B)$.

We verify the coefficient $q-2$ on the left. Let $\theta$ be a wedge
of logarithmic differentials of a transcendence basis chosen among the
nonconstant coordinates on $W$ (use $1$ in dimension zero). Shrink
$W^0$ further so that these coordinates are units, with the same
$o(B)$ cost. In homogeneous coordinates $[U:V]$ let
$\ell_i=U+r_i V$ for finite targets and $\ell_q=V$ for the optional
last target. For $2\le j\le q$ the forms
\[
 \omega_j=\theta\wedge\dlog(\ell_j/\ell_1)
\]
are sections of $K_X+\cB$. They are regular on the open part. At the
generic point of any boundary divisor, logarithmic differentials of
rational functions have at most simple logarithmic poles, and at most
one normal differential can occur in a nonzero wedge.

On the affine chart $V=1$, differentiation along the base disappears
after wedging with $\theta$. Clearing the common denominator
$\prod_i\ell_i$ identifies the projective coordinates of the forms
with evaluations of the binary forms
\[
 c_j\prod_{i\ne1,j}\ell_i,\qquad
 c_j=r_1-r_j\ \text{for a finite }j,\qquad c_q=-1\ \text{at infinity}.
\]
Here the last assignment is used only if $\delta=1$. Indeed, for
finite $j$ the affine coefficient is
$(r_1-r_j)/((z+r_1)(z+r_j))$, and the infinite target gives
$-1/(z+r_1)$. Homogenization to degree $q-2$ inserts the factor $V$
in each finite column when infinity is marked.
These $q-1$ forms of degree $q-2$ are a basis, as is seen by evaluation
at the targets indexed by $2,\ldots,q$. Their coefficient matrix and
its inverse have projective height $o(B)$ by the fixed-size minor
formulas. Thus the projective height of the section values differs
by $o(B)$ from that of the Veronese vector of $[u:v]$, which is
$(q-2)h(z)$. Now apply \eqref{sections} and \eqref{tv}. This
contradicts the chosen subsequence.
\end{proof}

\section{A prime exponential sum}\label{exp}
Write $\ee(t)=\exp(2\pi i t)$. For the valuations of one factorial,
Ma \cite[Theorem~3.1]{Ma} treats reciprocal-power phases with a common
scale multiplying a fixed frequency vector. We need coefficients that
can vary independently, including cancellation between terms of the
same size. We give the subinterval and bilinear estimates in this
generality.

\begin{lemma}\label{deriv}
Fix $k\ge2$ and $0<\alpha<1/2$. Let $I$ have length at most $M$,
and let $g$ be a real $C^k$ function on $I$ with
\[
 |g^{(k)}(t)|\asymp W M^{-k},\qquad M^\alpha\le W\le M^{k-\alpha}.
\]
Then $\sum_{n\in I\cap\Z}\ee(g(n))\ll M^{1-\eta}$ for some $\eta>0$,
with constants depending only on $k,\alpha$ and the comparison constants.
\end{lemma}
\begin{proof}
The second derivative test \cite{GK} gives
$O(\sqrt W+M/\sqrt W)$ when $k=2$. Suppose $k\ge3$. For the sum $S$
and the sums $S_h$ of the differences $g(t+h)-g(t)$ on $I\cap(I-h)$,
van der Corput differencing gives
\[
 |S|^2\ll M^2/H+(M/H)\sum_{1\le h<H}|S_h|.
\]
This remains valid for short $I$ by extending the summands by zero.
Take $H=\lfloor M^{1-\alpha/2}\rfloor$ if $W\le M^{k-1}$, and
$H=\lfloor M^{\alpha/2}\rfloor$ otherwise.
The terms with $h<HM^{-\alpha/4}$ contribute $O(M^{2-\alpha/4})$.
For the rest, the derivative of order $k-1$ of the difference has
magnitude comparable to $hW M^{-k}$ since $g^{(k)}$ has constant
sign. In both ranges the new scale $hW/M$ lies between
$M^{\alpha/5}$ and $M^{k-1-\alpha/5}$ for large $M$. The induction
hypothesis with $\alpha/5$ gives a power saving.
\end{proof}

\begin{lemma}\label{prime}
Let $J$ be a fixed positive integer and $0<\delta<C$ be fixed. If
\[
 f(t)=\sum_{j=1}^J a_j t^{-j},\qquad
 X^\delta\le T=\max_j |a_j|X^{-j}\le X^C,\qquad a_j\in\R,
\]
then for some $\eta>0$ depending only on $J,\delta,C$,
\[
 \sum_{X<p\le2X}\ee(f(p))\ll X^{1-\eta}.
\]
\end{lemma}
\begin{proof}
We first estimate ordinary integer sums on any subinterval of
$[M,2M]$ with $X^{1/5}\le M\le2X$. Write $g$ for a phase of the
same form, with coefficients $b_j$ and scale
$T_M=\max_j|b_j|M^{-j}$ in $[X^{\delta'},X^{C'}]$ for fixed
$0<\delta'<C'$. Choose a fixed $k\ge2$ so large that
$T_M\le M^{k-1}$. For $G(y)=g(My)/T_M$ the expression
$y^{k+J}G^{(k)}(y)$ is a polynomial of degree at most $J-1$.
Its coefficients are bounded in terms of $k,J$, and at least one has
absolute value at least one.

On $1\le y\le2$ the set $|G^{(k)}(y)|<X^{-\delta'/2}$ has length
$O(X^{-\delta'/(2J)})$. Indeed, if its measure is $l>0$, interpolate
the polynomial at $J$ points separated by $\gg_J l$. Each coefficient
is then $O_{k,J}(X^{-\delta'/2}l^{1-J})$, which suffices, including
the constant polynomial case. The set has a bounded number of
components, by clearing powers of $y$ in the level equations.
Its lattice contribution is therefore $O(MX^{-\delta'/(2J)}+1)$.
On the complement split the derivative magnitude dyadically, into
$O(\log X)$ intervals in total by the same level-set bound.
On each interval the scale of $|g^{(k)}|M^k$ is between a constant
times $X^{\delta'/2}$ and $O(M^{k-1})$. Lemma~\ref{deriv} with a
sufficiently small fixed $\alpha$ proves a uniform bound
$O(MX^{-\eta_0})$ for some $\eta_0>0$, after decreasing the exponent
to absorb logarithms.

For the passage to primes let $\Lambda$ be the von Mangoldt function,
$\mu$ the M\"obius function, and $\mathbf 1$ the constant arithmetic
function. Use Dirichlet convolution, with subscripts denoting
restriction of the argument. For $U=V=\lfloor X^{1/4}\rfloor$,
Vaughan's identity \cite[Section~13.4]{IK} in the form
\begin{equation}\label{vaughan}
 \Lambda=\Lambda_{\le V}+\mu_{\le U}*\log
 -\mu_{\le U}*\Lambda_{\le V}*\mathbf 1
 +\mu_{>U}*\Lambda_{>V}*\mathbf 1
\end{equation}
follows from $\log=\Lambda*\mathbf 1$ and $\mu*\mathbf 1$ being the
convolution identity. Work on $(X,Y]$ for any $Y\le2X$ with $Y>X$.
The first term vanishes. The next two have a short variable
$m\le X^{1/2}$, of weight at most $1+\log m$ since
$\sum_{l\mid m}\Lambda(l)=\log m$. For the other variable the phase
$f(mn)$ has scale $T$ at $X/m$ and the extra weight $\log n$ when
present is handled by partial summation. The ordinary sum estimate
and summation over $m$ give a power saving.

In the last term group $\mu_{>U}$ against $\Lambda_{>V}*\mathbf 1$.
On a dyadic block with $m\asymp M$, $n\asymp N$, we have
$MN\asymp X$, $M,N\gg X^{1/4}$ and weights $O(\log X)$.
By Cauchy--Schwarz in $m$ the block sum $S_{M,N}$ satisfies
\[
 |S_{M,N}|^2\ll M(\log X)^4 \sum_{n,n'\asymp N}
 \left|\sum_{m\in I(n,n')}\ee(f(mn)-f(mn'))\right|,
\]
where $I(n,n')$ is the intersection of the dyadic interval and the
two product restrictions. With $\gamma=\min(\delta/3,1/10)$ there are
$O(N^2X^{-\gamma}+N)$ pairs with $|n-n'|\le NX^{-\gamma}$.
Use the trivial bound for them. Otherwise the mean value theorem gives
\[
 \max_j |a_j(n^{-j}-{n'}^{-j})|M^{-j}
 \asymp_{J} T|n-n'|/N .
\]
This lies between fixed positive powers of $X$ after a harmless
adjustment of exponents. The ordinary sum estimate applies again.
The squared block sum is thus $O(X^{2-\eta_1})$ for some $\eta_1>0$.
Summing the blocks, removing prime powers of exponent at least two
at cost $O(X^{1/2}\log^2 X)$ and applying partial summation proves
the lemma.
\end{proof}

\section{Joint valuations of factorials}\label{val}
Howe, Huffman, Kohlmeyer and Kruer \cite{HHKK} consider a fixed
finite set of primes and vary the factorial argument. Here a single
prime varies and we look at several prescribed arguments at once.
We require only a positive proportion for each residue vector.
Distinct
indices may satisfy linear relations with small integer coefficients.
It is therefore important to identify the limiting tori before
applying the floor function.

\begin{lemma}\label{joint}
Fix integers $m\ge1$, $Q\ge2$ and a real $\delta>0$. Along a sequence
$x\to\infty$, let $n_1<\cdots<n_m$ be integers with $n_i\asymp x$
and successive differences at least $x^\delta$. There are a
subsequence and a fixed $\beta>0$ such that, for $X=x^\beta$,
every vector in $(\Z/Q\Z)^m$ occurs as
\[
 (v_p(n_1!),\ldots,v_p(n_m!))\pmod Q
\]
for a positive lower proportion of the primes in $(X,2X]$.
\end{lemma}
\begin{proof}
By diagonal extraction assume that for each $h\in\Z^m$ the limit
\[
 \alpha(h)=\lim\frac{\log(1+|h\cdot n|)}{\log x}
\]
exists. These limits take only finitely many distinct values in
$[0,1]$. Indeed $\alpha(h+h')\le\max(\alpha(h),\alpha(h'))$ and
$\alpha(bh)=\alpha(h)$ for every nonzero integer $b$. The subgroups
cut out by upper thresholds are saturated, so each strict inclusion
in this chain increases the rank. In particular there is a smallest
positive value since each coordinate vector has value one.

Choose $\beta>0$ so small that the first $m(Q-1)$ positive multiples
of $\beta$ lie below that smallest positive value. Also require
that no positive multiple of $\beta$ be a value of $\alpha$.
Put $J=\lfloor1/\beta\rfloor$ and $\T=\R/\Z$. For $1\le j\le J$
let $H_j\subset\T^m$ be the annihilator of
$\{h:\alpha(h)<j\beta\}$. These are connected subtori by saturation.
Their coordinate projections are onto since $\alpha(e_i)=1>j\beta$.

\smallskip\noindent\textit{The limiting distribution.}
As $p$ ranges over primes in $(X,2X]$, the uniform empirical measures of
\begin{equation}\label{vector}
 \left(\frac{n}{Qp^j}\bmod 1\right)_{1\le j\le J}
\end{equation}
converge to product Haar probability measure on $\prod_j H_j$.
For a fixed character $(h_j)_j$, the phase is
$\sum_j (h_j\cdot n)/(Qp^j)$. If $\alpha(h_j)<j\beta$ for every $j$,
it tends uniformly to zero. Otherwise at least one inequality is
strictly reversed. The maximum coefficient scale in Lemma~\ref{prime}
is then between two fixed positive powers of $X$. That lemma and
the prime number theorem make the character average tend to zero.
These limits are exactly the Fourier coefficients of the stated
measure, proving weak convergence.

\smallskip\noindent\textit{From characters to residues.}
Let $b(y)_i=\lfloor Q\{y_i\}\rfloor$, viewed modulo $Q$.
Legendre's formula and $p^{J+1}>n_m$ for large $x$ give the valuation
vector modulo $Q$ as the sum of $b$ applied to the layers of
\eqref{vector}. All discontinuity walls have Haar measure zero in
their respective tori by surjectivity of the coordinate projections.

The first $m(Q-1)$ tori are a common torus $H$ with real tangent space
\[
 V=\{v\in\R^m:h\cdot v=0\ \text{whenever }\alpha(h)=0\}.
\]
This rational subspace contains an integer vector $w$ with
$0<w_1<\cdots<w_m$. To see this, fix a basis of the real span of
the integer relations of exponent zero, chosen from those relations.
The orthogonal projection of $n$ to $V$ differs from $n$ by
$x^{o(1)}$ in each coordinate, since the scalar products with
the finitely many basis vectors have this bound. Hence the projection
has positive, strictly increasing coordinates for large $x$.
Approximate one such projection by a rational vector in $V$ and
clear denominators.

Follow the line $tw\bmod1$ in $H$. When $t$ crosses $1/(Qw_i)$,
the $i$th digit increases by one. All earlier coordinates remain
in their first digit interval. Later coordinates may cross walls
simultaneously, including a wrap at zero. Choose points just before
and after the crossing which lie on no wall. This gives two
relatively open sets of positive Haar measure with digit vectors
$v_i$ and $v_i+d_i$, where $(d_i)_k=0$ for $k<i$ and
$(d_i)_i=1$. The $d_i$ form a basis modulo $Q$, since the
corresponding integer matrix can be taken triangular with diagonal one.

Assign a disjoint group of $Q-1$ early layers to each $i$. In that
group take the second open set on any $j_i$ layers and the first
on the rest. The total sum changes by $\sum_i j_i d_i$ from a
fixed offset. The remaining layers can be fixed in any positive
measure digit cells. As $0\le j_i<Q$ vary, all target vectors occur
on sets of positive product measure. The zero-boundary observation
and weak convergence give the assertion.
\end{proof}

\begin{corollary}\label{separate}
Let $n_0<\cdots<n_l$ satisfy the comparability and separation assumptions
of Lemma~\ref{joint}. Put
\[
 T_i=n_i!/n_0!\quad(1\le i\le l),\qquad Y=M^2/n_0!,
\]
where $M$ is any nonzero integer, allowed to vary. A nonzero polynomial
in $(T_1,\ldots,T_l,Y)$ of fixed finite monomial support with varying
rational coefficients of logarithmic height at most $x^{o(1)}$ cannot
vanish infinitely often. The assertion includes polynomials omitting $Y$.
\end{corollary}
\begin{proof}
On a putative infinite subsequence write the terms as
$c_{u,h}T^uY^h$ with fixed nonzero support. Take a power of two $Q_0\ge2$
larger than all $|h-h'|$. Choose an integer vector $w$ separating the
distinct exponents $u$ by their scalar products. Fix a sufficiently
large multiple $Q$ of $Q_0$ so that the values $Q_0 u\cdot w$
are distinct modulo $Q$ for distinct $u$. Apply Lemma~\ref{joint}
with the prescribed residues
\[
 v_p(n_0!)\equiv1,\qquad v_p(n_i!)\equiv 1+Q_0 w_i\pmod Q .
\]
The primes supplied have total log weight $\gg x^\beta$, whereas
those dividing any numerator or denominator of a nonzero coefficient
have total log weight at most $x^{o(1)}$. Choose a supplied prime
avoiding the latter set. Then $v_p(Y)$ is odd. Different $h$ give
distinct term valuations modulo $Q_0$, and for equal $h$ different
$u$ give distinct valuations modulo $Q$. The sum has a unique term
of least valuation and cannot vanish.
\end{proof}

\section{Two estimates for a cross-ratio}\label{cross}
For four indices as in Proposition~\ref{cluster} put
\begin{gather*}
 F=n_1!,\qquad R_i=n_i!/F,\qquad z=A/F,\qquad
 (R_1,R_2,R_3,R_4)=(1,r,rs,rst),\\
 L=\log R_4,\qquad B=\max\{x,L,h(z)\}.
\end{gather*}
Here $r,s,t$ are the consecutive factorial ratios. Each tends to
infinity. We first show
\begin{equation}\label{radbudget}
 \log\rad(R_4)=o(B).
\end{equation}
If $B/x\to\infty$, the bound $\vartheta(x)=O(x)$ suffices.
If $B=O(x)$, then $k=x-n_1=O(x/\log x)$ since $L\ge k\log n_1$.
As $R_4=\binom{x}{k}k!$,
\[
 \log\rad(R_4)\le k\log(\ee x/k)+O(k)=o(x).
\]
These cases suffice by passing to a further subsequence of any
purported counterexample.

\subsection{Genericity on the base and in the fiber}
Assume provisionally that
\begin{equation}\label{large}
                    L\gg B
\end{equation}
along a sequence. After extraction let the tuple $(R_2,R_3,R_4)$
be generic on its closure $W\subset\G^3$. Also arrange that each
$\log(n_{i+1}-n_i)/\log x$ has a limit. Call a gap large if its limit
is positive. The other gaps have size $x^{o(1)}$. At least one gap is
large, since $L\le(x-n_1)\log x$ and $B\ge x$.

\begin{lemma}\label{genericz}
Under \eqref{large} the pairs $((R_2,R_3,R_4),z)$ are generic on
$W\times\PP^1$.
\end{lemma}
\begin{proof}
Select $n_1$ and the right endpoints of all large gaps. The selected
indices are comparable and separated by at least $x^\delta$ for a
fixed $\delta>0$. Each $R_i$ is the factorial ratio at the most
recent selected index, multiplied by a factor whose logarithmic
height is $x^{o(1)}$. Indeed, the intervening factors number
$x^{o(1)}$ and are at most $x$.

If genericity fails, some nonzero polynomial over $\Q[W]$ vanishes
at $Y=1+z=m_1^2/F$ infinitely often, where $m_i$ is the positive
root at $n_i$. We can take rational coefficients by descent, or by
expanding a finite set of algebraic coefficients in a rational basis.
Clear Laurent monomials in the base variables. At least one coefficient
of a power of $Y$ remains nonzero after specialization of the base,
by genericity on $W$. Substitute the expressions for the $R_i$ just
described and collect like monomials in the selected ratios and $Y$.
All coefficients have logarithmic height at most $x^{o(1)}$ since
the degrees and number of operations are fixed. They cannot all
vanish, by the preceding specialization. After fixing their support
on a subsequence this contradicts Corollary~\ref{separate}.
\end{proof}

\subsection{A lower bound from cancellation}
Choose three members $i<j<k$ of $\{n_1,n_2,n_3,n_4\}$ and put
$U=j!/i!$ and $V=k!/j!$. We claim that
\begin{equation}\label{gcd}
 \log\gcd(U-1,V-1)=o(B).
\end{equation}
In fact, if the left side is $\gg B$ along a subsequence, then
$j-i,k-j\gg x/\log x$. By Corollary~\ref{separate} applied to
$U,UV$, the pair $(U,V)$ is generic on $\G^2$ because the change
of torus coordinates is invertible.

Blow up $\PP^1\times\PP^1$ at $(1,1)$, with exceptional divisor $E$.
Let $\cB$ be the sum of the strict transforms of the four coordinate
zero and pole divisors. The center is disjoint from them, so the
canonical divisor formula gives $K_X+\cB\sim E$. The lifted sequence
is generic, with ample height $O(B)$ and truncated count at most
$\log\rad(UV)+O(1)=o(B)$ by \eqref{radbudget}. At a finite prime the
local contact with $E$ is the order of the pullback of the ideal
$(U-1,V-1)$, namely $\min(v_p(U-1),v_p(V-1))$. The archimedean
contribution is bounded below since $E$ is effective. This is the
usual interpretation of gcd as a height on a blow-up \cite{Sil}.
Thus
\[
 \log\gcd(U-1,V-1)\le h_E+O(1)\le o(B)
\]
by \eqref{tv}, a contradiction.

Define
\begin{equation}\label{lambda}
 \lambda=\frac{(R_3-R_1)(R_4-R_2)}{(R_4-R_1)(R_3-R_2)}
         =\frac{(rs-1)(st-1)}{(rst-1)(s-1)}.
\end{equation}
The common divisor of the displayed numerator and denominator
divides the product of their four pairwise gcds. These are
\[
 \gcd(rs-1,t-1),\quad\gcd(r-1,s-1),\quad
 \gcd(st-1,r-1),\quad\gcd(t-1,s-1),
\]
by reducing the longer product modulo the shorter factor minus one.
Each is covered by \eqref{gcd}. Reading the reduced denominator gives
\begin{equation}\label{lower}
 h(\lambda)\ge L+\log s-o(B).
\end{equation}

\subsection{An upper bound from a proper double cover}
The following construction keeps the collision locus of the
branch sections in the base. Deleting it at this stage could cost
a positive multiple of $B$ in the counting function.

\begin{lemma}\label{bican}
Assume \eqref{large}. Then $h(\lambda)=o(B)$.
\end{lemma}
\begin{proof}
Over $W\times\PP^1$ form the double cover given on two charts by
\begin{equation}\label{double}
 y^2=\prod_{i=1}^4(z+R_i),\qquad
 (y/z^2)^2=\prod_{i=1}^4(1+R_i/z).
\end{equation}
Each chart is finite free of rank two over its base. Over the
geometric generic fiber the four roots are distinct, so the right
side is not a square. Freeness and the generic calculation imply
geometric integrality of the cover. It is proper over $W$.
There is a rational lift of each term, given by
$y=m_1m_2m_3m_4/F^2$. The lifts are generic since the morphism is
finite and a proper closed subset of the integral cover has image
of smaller dimension. Here we use Lemma~\ref{genericz}.

Take a projective resolution of the cover, then a smooth projective
compactification $X$ of the resolution with simple normal crossings
boundary $\cB$. Use a resolution isomorphic over the smooth locus.
In particular, the open part $X^\circ=X\setminus\cB$ is proper over
$W$, and the resolution divisors inside $X^\circ$ have not been
added to $\cB$. The dimension is $\dim W+1\le4$. The generic lifts
eventually avoid all indeterminacy loci, so define generic rational
points $P$ of $X$. Equation \eqref{double} gives $h(y)=O(B)$,
and the rational map height bound gives $h_H(P)=O(B)$ for a fixed
ample $H$ on $X$.

Spread out the proper map $X^\circ\to W$ and the compactification
away from a fixed finite set of primes. This is possible using
projective resolutions and models of the two charts. If $p\nmid R_4$
then each $R_i$ is a $p$-adic unit, so the base point extends over
$\Z_p$ in the closed torus model of $W$. By properness the rational
lift extends in $X^\circ$. Uniqueness in the separated model of $X$
shows that its reduction misses the boundary. This also applies
when $z$ has a pole or two sections meet modulo $p$. Therefore
\begin{equation}\label{propercount}
 N_{\cB}^{(1)}(P)\le\log\rad(R_4)+O(1)=o(B).
\end{equation}

Choose a transcendence basis of $\Q(W)$ among the $R_i$ and let
$\theta$ be the wedge of their logarithmic differentials, with the
empty wedge equal to one. Consider the rational top forms
\[
 \eta_{ij}=\theta\wedge\dlog\frac{z+R_i}{z+R_j}
 =\frac{R_j-R_i}{(z+R_i)(z+R_j)}\,\theta\wedge\de z.
\]
We claim that for distinct $i,j,k,l$, the tensor
$\eta_{ij}\otimes\eta_{kl}$ is a nonzero global section of
$2(K_X+\cB)$. Nonvanishing at the generic point follows from
separability. It suffices to check the order at each prime divisor
of the smooth $X$.

\smallskip\noindent\emph{Boundary divisors.}
Every differential in either wedge is logarithmic. At a generic
boundary point each wedge has at most one simple pole.

\smallskip\noindent\emph{Vertical divisors in the open part.}
Let $E$ be a prime divisor whose image does not dominate $W$.
All the $R_i$ are units on $X^\circ$, so $\theta$ is regular.
Its restriction to the tangent directions of $E$ vanishes because
the image has dimension less than $\dim W$. With a local parameter
$t$ at $E$ write the argument of the logarithmic derivative as
$t^m u$ for a unit $u$. The possible pole is
$m\theta\wedge\de t/t$. Its residue vanishes by the restriction
just observed. Explicitly, locally at the generic point one can write
$\theta=\de t\wedge\alpha+t\beta$ with $\alpha,\beta$ regular, so
$\theta\wedge\de t/t$ is regular. This treats divisors above
collisions and above singularities of the base.

\smallskip\noindent\emph{Horizontal divisors.}
On the generic fiber, at either point above infinity the quotients
inside the logarithmic derivatives are units. At $z=-R_i$ the
function $z+R_i$ vanishes to order two. Thus $\eta_{ij}$ has
at most a simple pole, while the denominators of $\eta_{kl}$
are units there and
$\theta\wedge\de z=\theta\wedge\de(z+R_i)$ vanishes to order at
least one. This cancels the pole in the tensor. The same argument
applies at each of the other three branch points, and no other
poles are possible.

The ratio of the sections $\eta_{13}\otimes\eta_{24}$ and
$\eta_{14}\otimes\eta_{23}$ equals $\lambda$. Hence
\[
 h(\lambda)\le 2h_{K_X+\cB}(P)+O(1)\le o(B)
\]
by \eqref{sections}, \eqref{tv} and \eqref{propercount}, as claimed.
\end{proof}

\section{Clustering and the fifth square}\label{end}
\subsection{Proof of Proposition~\ref{cluster}}
Combining \eqref{lower} with Lemma~\ref{bican} contradicts
\eqref{large}. It follows that $L=o(B)$ with
$B=\max\{x,L,h(z)\}$. We still have to bound $h(z)$, since it may
have determined the scale.

Suppose along a subsequence that $B/x\to\infty$. Then $h(z)=B$
eventually, and all four $R_i$ have height $o(B)$. Write $z=u/v$
in lowest terms and put $G=\gcd(A,F)$. We have
\[
 v=F/G,\qquad u+vR_i=m_i^2/G>0.
\]
For each $p>x$ every exponent in $u+vR_i$ is even.
Mark the three finite points $-R_1,-R_2,-R_3$ and infinity.
Lemma~\ref{moving} gives
\begin{align*}
 2B&\le \log\rad\!\left(v\prod_{i=1}^3(u+vR_i)\right)+o(B)\\
 &\le\vartheta(x)+\tfrac12\sum_{i=1}^3\log(u+vR_i)+o(B)
 \le\tfrac32 B+o(B),
\end{align*}
where $\log(u+vR_i)\le h(z)+L+\log2$. This is impossible.
Consequently $B=O_\rho(x)$ and $L=o(x)$, proving the proposition.
\hfill$\square$

\subsection{Bringing the smallest index into range}
Suppose there are five solutions at $a<b<c<d<e$ with $e$ unbounded,
and pass to a sequence on which $e\to\infty$. We can exclude $A=0$,
since by Bertrand's postulate every $n!\,$ with $n\ge2$ has a prime
factor of exponent one. For roots $m_a,m_b$ the positive factorization
\[
 (m_b-m_a)(m_b+m_a)=b!-a!
\]
gives $m_b<b!$ and $|A|\le(b!)^2$. On the other hand
Lemma~\ref{single} at $e$ gives
\[
 \log(e!)\le\log|A|+h(A/e!)\ll e+\log|A|.
\]
Stirling's formula now implies $b\gg e$, so
Proposition~\ref{cluster} applies to $b,c,d,e$. In particular
\[
 \log(e!/b!)=o(e),\qquad h(A/b!)=O(e).
\]
All prime factors of $A$ exceeding $b$ divide the numerator of
$A/b!$ in lowest terms. Thus
\[
 \log\rad(A)\le\vartheta(b)+h(A/b!)=O(e).
\]
Apply Lemma~\ref{single} again, now at $a$, to get $h(A/a!)=O(e)$.
Taking the quotient of $A/a!$ and $A/b!$ gives
$\log(b!/a!)=O(e)$, so $\log(e!/a!)=O(e)$. If $a\le e/2$, the
last $\lfloor e/2\rfloor$ factors alone contradict this bound for
large $e$. Hence $a>e/2$ eventually, and in fact $e-a=O(e/\log e)$.
Using Proposition~\ref{cluster} a second time, on $a,b,c,e$, gives
\begin{equation}\label{narrow}
 a\sim e,\qquad L=\log(e!/a!)=o(a),\qquad h(A/a!)=O(a).
\end{equation}

\subsection{Five finite targets}
Write the five indices as $n_1,\ldots,n_5$, set $F=a!$ and
$R_i=n_i!/F$, and use $z=A/F=u/v$, $v>0$, in lowest terms.
Put $G=\gcd(F,A)$ and write $G=g^2s$ with $s$ squarefree.
For each $i$ the integer $m_i^2$ is divisible by $G$, and hence
$m_i$ is divisible by $gs$. It follows that
\begin{equation}\label{squares}
 u+vR_i=m_i^2/G=s\,q_i^2,\qquad q_i=m_i/(gs)\in\Z_{>0}.
\end{equation}
Since $R_1=1$ and $\gcd(u,v)=1$, we have $\gcd(s,v)=1$ and
$s\mid R_2-1$. In particular $\log s\le L=o(a)$.
As $F=g^2sv$, we have $\sfk(F)=s\,\sfk(v)$. The prime number
theorem on $(a/2,a]$ gives
\[
 h(z)\ge\log v\ge\log\sfk(F)-\log s
 \ge\vartheta(a)-\vartheta(a/2)-o(a)=a/2+o(a).
\]
Together with \eqref{narrow} this yields $h(z)\asymp a$.

We can now mark all five finite points $-R_i$ and leave infinity
unmarked. The $R_i$ are distinct and have height $o(a)$. By
Lemma~\ref{moving} with $B=a$ and by \eqref{squares},
\begin{align*}
 3h(z)
 &\le \log\rad\!\left(\prod_{i=1}^5(u+vR_i)\right)+o(a)\\
 &\le \log s+\sum_{i=1}^5\log q_i+o(a)\\
 &\le \tfrac52 h(z)+o(a).
\end{align*}
Here $\log(u+vR_i)\le h(z)+L+\log2$. The difference between the
two coefficients contradicts the lower bound for $h(z)$.
Thus the largest index in any five solutions is bounded. Each
fixed pair $a<b$ gives only finitely many possible shifts, by the
positive factorization of $b!-a!$ above. This proves
Theorem~\ref{main}.\hfill$\square$

\subsection*{Why this argument stops at five}
With four finite targets and no mark at infinity, the coefficient on
the left of \eqref{movingest} is $4-2=2$, while the four square
factors contribute at most $4/2=2$ times the height to first order.
Marking infinity introduces the radical of $v$, which need not be
small on this scale. Thus the last comparison gives no contradiction
for four solutions.

\subsection*{Statement on the use of AI}
OpenAI's Codex generated the proof strategy, the mathematical
derivations and the manuscript text in an interactive session with
a human who posed the research question and directed the investigation.
Codex also assisted with literature searches and checks of the
arguments. The new proofs in this article have not been formally
verified or independently refereed.

\end{document}